\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}\usepackage{microtype}
\usepackage[hidelinks,pdfauthor={Etsuo Kato},pdftitle={Quasianalytic phases and uniform level bounds for translates of Abel transitions}]{hyperref}
\title[Quasianalytic phases and uniform level bounds]{Quasianalytic phases and uniform level bounds for translates of Abel transitions}
\author{Etsuo Kato}
\date{1 January 2027}

\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}\z@
  {.5\linespacing\@plus.7\linespacing}{.3\linespacing}{\normalfont\bfseries}}
\makeatother
\begin{document}
\begin{abstract}
Let $Q(t)=H(t)-t$ be the displacement of the transition between increasing analytic Abel coordinates for two distinct exponential maps. Earlier work of the author established smooth convergence of the unit profiles. We give derivative bounds for all late profiles and their periodic limit in one quasianalytic Denjoy--Carleman class independent of the maps and coordinates. For each fixed $m$, every nontrivial linear combination of $m$ distinct nonnegative translates of $Q$ takes any prescribed value only a bounded number of times per sufficiently late unit interval. Both the bound and the threshold are independent of coefficients and shifts, even as shifts coalesce. We eliminate the decaying errors by first-order differential operators and control the normalized periodic sums by polynomial boundedness. We also characterize definability of time multiplication by the widths attained on consecutive translation intervals by a definable, jointly continuous family of time-valued observations.
\end{abstract}
\maketitle
\section{Translated profiles and the multiplication problem}

Put $Q(t)=H(t)-t$ for the displacement of a change of Abel time. We ask how often a linear combination of translates of $Q$ can take a prescribed value on a unit interval. A difficulty already occurs for two translates one period apart. Their limiting phases cancel, leaving a difference that tends rapidly to zero. A compactness argument for the phases alone cannot count its zeros.

Let $I=(c,\infty)$ be a common invariant ray for $E_p(x)=e^x-p$ and $E_q(x)=e^x-q$ with $p\ne q$. Let $A,B$ be real analytic on a neighborhood of $[c,\infty)$ with positive derivatives on $I$ and
\[
A(E_p(x))=A(x)+1,\qquad B(E_q(x))=B(x)+1\qquad (x\in I).
\]
Write $X=B^{-1}$, $H=A\circ X$ on $B(I)$ and $\mathcal M=(\mathbb R,<,+,H)$. Only the graph of the partial function $H$ is named. The endpoint values $A(c),B(c)$ are finite. Iterating the equations shows that both ranges are unbounded above, so they are open right rays. Definability allows parameters. We distinguish the time line of $\mathcal M$ from the interpreted numerical real exponential field $K$ of \cite[Lemma~1 and Theorem~2]{G3}. All statements about numerical values in $K$ use the external slope identification. An equation on a tail need only hold for all sufficiently large arguments.

\begin{itemize}
\item By \cite[Theorem~6.6]{T}, as applied in \cite[\ensuremath{\mathsection}1]{G} and \cite[\ensuremath{\mathsection}1]{G3}, $H(t)=t+P(t)+o(1)$ with a continuous one-periodic $P$ that is nowhere real analytic because $p\ne q$. In particular $P$ is nonconstant. The time integers are definable by \cite[Proposition~1.2]{G}.
\item \cite[Theorem~3]{G3} supplies a definable increasing homeomorphism $Y$ between a time tail and a numerical tail, externally $C^1$ with $Y\sim X$ and $Y'/X'\to1$.
\item The ordered parameter recovery theorem \cite[Theorem~7]{G3} gives the numerical constants $p,q$. Put $\delta=p-q$ and $T(t)=H^{-1}(H(t-1)+1)$. The Abel equations give $X(Tt)=E_p(X(t-1))=X(t)-\delta$ on a tail. Set $a=|\delta|$ and choose $R=T$ or $T^{-1}$ so that
\[
X(Rt)=X(t)+a.
\]
The chosen map is increasing and exceeds the identity on a tail.
\end{itemize}

\subsection{Main results}

\par\addvspace{5pt}\noindent\textbf{Theorem~1 (uniform derivative bounds).} There is a quasianalytic weight $M$ independent of the maps and coordinates, strongly log-convex in the sense that $M_j/j!$ is log-convex. For each fixed choice of maps and coordinates there are $C\ge1$ and an integer $n_0$ such that for all integers $n\ge n_0$ and $j\ge0$,
\[
\max\{\|Q^{(j)}(n+\cdot)\|_\infty,\|P^{(j)}\|_\infty\}
\le C^{j+1}M_j
\]
on $[0,1]$. The phase $P$ belongs locally to this Denjoy--Carleman class and
\[
Q(n+\cdot)\longrightarrow P(\cdot)\quad\text{in }C^\infty([0,1])\quad(n\to\infty,\ n\in\mathbb Z).
\]
There is a uniform bound on the number of points of any one level of $P$ in any unit interval. The same holds for $Q$ on sufficiently late unit intervals.

\par\addvspace{5pt}\noindent\textbf{Theorem~2 (two translates).} There are $T_0,C_0$ depending only on the fixed transition such that for all distinct $u,v\ge0$ and every $b\in\mathbb R$, the equation $Q(s+u)-Q(s+v)=b$ has at most $C_0$ solutions on each unit interval in $[T_0,\infty)$.

\par\addvspace{5pt}\noindent\textbf{Theorem~3 (finite sums).} For each integer $m\ge1$ there are $T_m,C_m$ depending only on $m$ and the transition such that, for distinct nonnegative shifts $u_i$ and arbitrary nonzero real coefficients $c_i$, every level of
\[
S(s)=\sum_{i=1}^m c_i Q(s+u_i)
\]
has at most $C_m$ points on each unit interval in $[T_m,\infty)$. Neither constant depends on the minimum spacing or the largest shift. For general data one first combines coincident shifts and deletes zero coefficients. For at most $m$ surviving terms one may take the maxima of $T_j,C_j$ over $1\le j\le m$. If all terms cancel, the resulting function is zero and each level set is empty or the whole interval.

Theorem~2 is the case $m=2$, $(c_1,c_2)=(1,-1)$ of Theorem~3. Its separate proof uses quasianalyticity and real derivative estimates. The general proof also uses o-minimality and polynomial boundedness \cite{RSW} and definability of types \cite{AG,MS94}. The compactness arguments give no explicit counting bounds or thresholds. None of these three theorems assumes a criterion for multiplication.

\subsection{The two lines and eventual invariance}

For the analytic results we use ordinary real variables throughout. The distinction between the two lines matters for definability in \ensuremath{\mathsection}4. For a sufficiently late $t_*$ define $\psi(v)=Y(t_*+v)-Y(t_*)$ for $v\ge0$ and extend by oddness. This gives a definable increasing homeomorphism from time onto $K$. Since the time integers are already definable, \cite[Proposition~4, (1)$\Leftrightarrow$(2)]{G3} shows that time multiplication is definable exactly when the induced structure on $K$ defines the numerical integers. We use this equivalence under the name integer transfer.

Since $X(R^jt)=X(t)+ja$ and $B'(x)=O(1/x)$ \cite[\ensuremath{\mathsection}2]{G3}, the orbit tends to infinity with gaps tending to zero. The points $R^jt$ partition the ray $[t,\infty)$ into successive intervals whose lengths tend to zero. We call a set nontrivially eventually invariant if both it and its complement are unbounded above and membership agrees at $t$ and $Rt$ for all sufficiently large $t$. In the external coordinate $X$ membership then repeats with period $a$. Thus every late interval $[t,Rt]$ meets both sets. This elementary fact is the only invariant-set input needed below.

\section{Regularity of the limiting phase}

For smooth coordinates, \cite[Lemma~4.2]{G} proves qualitative $C^\infty$ convergence on compact phase intervals. We give a quantitative proof for analytic coordinates to obtain a single weight controlling the entire sequence on a tail. For $(p,q)=(1,0)$ the inverse iteration in Lemma~2.1 is Walker's construction \cite{W}, starting at $g_0(x)=x$ and satisfying $g_{k+1}(x)=\log(1+g_k(e^x))$.

In the mixed-base tetration setting, Justus \cite[Theorem~5.7]{J1} obtains the periodic displacement under Hypotheses 2.2 and 2.4 on the real logarithmic channel and uniform growth. We use the full displacement, including its mean. With the additional smoothness and channel assumptions $(\mathrm{S})$ and $(\mathrm{R}')$, \cite[Theorem~D]{J2} proves $C^1$ convergence of the logarithmic tails and obtains an orientation-preserving $C^1$ circle diffeomorphism. We work on a high invariant ray and do not assume these mixed-base hypotheses.

For Kneser branches the research note \cite[pp.~1--5]{N} studies the real conjugacy and derivative estimates and states membership of the phase in every Gevrey class of order greater than one. Its Fourier envelope is a separate question. We give a common quasianalytic weight for all admissible coordinates and control finite profiles as well. We do not use the Fourier assertions of \cite{N}.

The limit $P(t)=\lim_{n\to\infty,\ n\in\mathbb Z}(H(t+n)-t-n)$ is definable on the time line by the order definition of a limit. Its lack of real analyticity \cite{T} leaves open the possibility of many small oscillations. We bound these by a derivative estimate. All differentiation in this paper is external.

\par\addvspace{5pt}\noindent\textbf{The weight for Theorem~1.} Define on $[1,\infty)$
\[
\begin{gathered}
\lambda(y)=\begin{cases}y&1\le y\le e,\\ y\lambda(\log y)&y>e,\end{cases}
\qquad \sigma(y)=\lambda(y)/y,\\
S_m=\sup_{y\ge1}\sigma(y)^m e^{-(y-1)/4},\qquad M_m=m!\,S_m.
\end{gathered}
\]
The factors $\lambda,\sigma$ are continuous and nondecreasing. The logarithmic derivative $\kappa=y\lambda'/\lambda$ is 1 below $e$ and satisfies $\kappa(y)=1+\kappa(\log y)/\log y$ above it. It is at most 2 by induction, separating $\log y<e$ from $\log y\ge e$ and taking one-sided limits at breaks. Thus $1\le\sigma(y)\le y$ and $0\le y\sigma'/\sigma\le 1$. Polynomial growth for each fixed power against exponential decay gives the maxima. The supremum of affine functions giving $\log S_m$ is convex, and $S_0=1$. At a maximizing point for $S_{m+1}$ the left derivative test gives $y\le4(m+1)$, also valid at 1. Hence
\[
M_{m+1}/M_m\le (m+1)\sigma(4(m+1))=\lambda(4(m+1))/4\le4(m+1)^2.
\]
The integral of $1/\lambda$ over $[1,e]$ repeats on each successive exponential image by substitution. Since $1/\lambda$ is nonincreasing, its divergent integral forces $\sum_{j\ge1}1/\lambda(4j)=\infty$. The ratio estimate gives $\sum M_m/M_{m+1}=\infty$. This is the Denjoy--Carleman quasianalyticity condition in the convention with the factorial included. The polynomial ratio bound gives closure under differentiation.

\par\addvspace{5pt}\noindent\textbf{Lemma~2.1 (inverse branches).} Put $y_k=E_q^{\circ k}(x)$, $L_r(z)=\operatorname{Log}(z+r)$ on the high right half-plane, and $g_k(x)=L_p^{\circ k}(y_k)$. On a fixed high ray $g_k$ converges in $C^\infty$ on compact intervals to a conjugacy $g$ satisfying
\[
g\circ E_q=E_p\circ g,\qquad g(x)=x+\delta e^{-x}+O(e^{-2x}),\qquad g'(x)\to1.
\]
For some $C_1$ independent of $x,k,m$ on this ray,
\[
|(g_{k+1}-g_k)^{(m)}(x)|\le C_1^{m+1}M_m e^{-y_k/4}\qquad(k,m\ge0).
\]

\par\addvspace{5pt}\noindent\textbf{Proof.} Choose $x\ge x_0$ with $x_0$ sufficiently large that $y_{i+1}\ge y_i+1$ and the following estimates hold. For $i\ge1$, $r=p,q$ and $|z-y_i|<y_i/2+1$,
\[
\left|\frac{z+r}{y_i+q}-1\right|\le 3/4.
\]
Thus $|L_r(z)-y_{i-1}|\le\log 4<2$ by the logarithm series, and $|L_r'|\le1/2$. These disks nest under either inverse step. In particular $g_k(x)$ stays within 2 of $x$, on the original ray.

The bound on $\kappa$, together with $\log y_i=y_{i-1}+O(e^{-y_{i-1}})$, gives
\[
\frac{y_i'}{\lambda(y_i)}
=\frac{y_{i-1}'}{\lambda(y_{i-1})}
\left(1+\frac q{y_i}\right)
\frac{\lambda(y_{i-1})}{\lambda(\log y_i)}
\le\frac{y_{i-1}'}{\lambda(y_{i-1})}(1+C e^{-y_{i-1}}).
\]
Indeed integrate the bound $2/u$ on the logarithmic derivative of $\lambda$ between the two arguments. The product is uniformly bounded, so $y_k'/y_k\le C_2\sigma(y_k)$.

Write $y=y_k$. Here $\mathbb D$ denotes an open disk. For $k=0$ both iterates are identities. Each inverse step is holomorphic and injective on its disk because the translated disk lies in the right half-plane. Nesting therefore gives a univalent inverse on the initial disk. The map $L_q^{\circ k}$ on $\mathbb D(y,y/2)$ has derivative $1/y_k'$ at $y$. By Koebe's quarter theorem its image contains $\mathbb D(x,y/(8y_k'))$. On the latter disk $w=E_q^{\circ k}(z)$ lies in $\mathbb D(y,y/2)$. The real germ of $g_{k+1}-g_k$ extends there as
\[
L_p^{\circ k}\bigl(w+\operatorname{Log}(1+\delta e^{-w})\bigr)-L_p^{\circ k}(w).
\]
The identity is first taken on real inputs. This expression continues the germ even where the principal logarithm of $e^w+\delta$ would change branch. The perturbation has modulus at most $2|\delta|e^{-y/2}<1$, and the derivative of the outer iterate on the enlarged disk $\mathbb D(y,y/2+1)$ has modulus at most 1, including $k=0$. Cauchy's estimate gives
\[
|(g_{k+1}-g_k)^{(m)}(x)|
\le 2|\delta|m!(8C_2\sigma(y))^m e^{-y/2}
\le C_1^{m+1} M_m e^{-y/4}.
\]
Summation proves local smooth convergence to $g$ with the asserted bounds on each compact interval, since $g_0(x)=x$. For $m=0$ the real increment is bounded by $2|\delta|e^{-y}$, and the sum from $k=1$ onward is $O(e^{-y_1})$ because $y_k\ge y_1+k-1$. The first increment is $\log(1+\delta e^{-x})=\delta e^{-x}+O(e^{-2x})$, giving the expansion. The estimate for $m=1$ gives $g'(x)\to1$. Passing to the limit in $g_k(E_q x)=E_p(g_{k+1}(x))$ gives $g\circ E_q=E_p\circ g$ on a tail. Thus $g'>0$ after increasing the threshold. \unskip\nobreak\hfill\ensuremath{\square}

\par\addvspace{5pt}\noindent\textbf{Relation to change of base.} Trappmann and Kouznetsov \cite[``Change of base'']{TK} prove smoothness and positivity of the derivative of their base-change limit $\mu_{\alpha,\gamma}$ for $1<\alpha<\gamma$ on the escaping ray. Their proof also uses shrinking complex disks and Cauchy estimates for each fixed order. Lemma~2.1 controls all orders with a single quasianalytic weight.

To identify the limits, put $D_b(t)=t\log b+\log\log b$ and $\nu_b=-\log\log b$ for $b>1$. Then $D_b(b^t)=E_{\nu_b}(D_b(t))$. For $p=\nu_\alpha$, $q=\nu_\gamma$ and sufficiently large $x$,
\[
(D_\alpha\circ\mu_{\alpha,\gamma}\circ D_\gamma^{-1})(x)=g(x).
\]
Applying the affine maps to the finite iterates in \cite{TK} amounts to replacing $L_p^{\circ n}(y_n)$ by $L_p^{\circ n}(D_\alpha(D_\gamma^{-1}(y_n)))$, where $y_n=E_q^{\circ n}(x)$. The inner affine map has positive slope, so the first logarithm leaves a bounded difference, uniformly in $n$. For $n\ge2$ and $x$ sufficiently large, both outputs then lie in the disk about $y_{n-1}$ used above. The remaining $n-1$ steps reduce the difference by a factor at most $2^{1-n}$. This comparison concerns $p>q$ and is independent of the proof of Theorem~1.

\par\addvspace{5pt}\noindent\textbf{Proof of Theorem~1.} Fix an integer $n_0$ sufficiently large. For $\theta$ in an open collar of $[0,1]$ let $x=X(n_0+\theta)$. The two Abel equations give
\[
Q(n_0+k+\theta)=A(g_k(x))-n_0-\theta,
\qquad P(\theta)=A(g(x))-n_0-\theta. \tag{1}
\]
The second equality in (1) follows from the first by smooth convergence and the known limit. Analytic composition on either side preserves the estimates. Indeed in the derivative divided by $m!$, the terms of order $r$ use ordered compositions $j_1+\cdots+j_r=m$ with positive parts. Analytic factors contribute at most geometric bounds on compact subintervals. The remaining weight is either $S_r\le S_m$ or $\prod S_{j_i}\le S_m$ by log-convexity and $S_0=1$. The number of compositions is at most $2^m$. The partial sums in Lemma~2.1 have the same bounds uniformly in $k$ on the fixed compact input interval. Their images stay in a common compact subset of the domain of $A$. Hence the composition constants are independent of $k$, giving the asserted estimate for every profile as well as the limit.

At every point some positive derivative of $P$ is nonzero, since otherwise quasianalyticity applied after subtracting the value forces constancy, contrary to \cite{T}. Cover $[0,1]$ by finitely many intervals on each of which one such derivative of order $r$ is bounded away from zero. The corresponding derivatives of the profiles are also nonzero there for all large $k$ (shrink to a finite closed cover first). Rolle's theorem gives at most $r$ points per level on that interval. Sum the bounds and use two consecutive integer intervals for arbitrary unit intervals. \unskip\nobreak\hfill\ensuremath{\square}

\par\addvspace{5pt}\noindent\textbf{Corollary~4 (the phase alone).} Let $\mathcal S_0$ be the real field with restricted functions of the above class on compact boxes, with estimates on neighborhoods. On the ordered additive time line name $P$, all bounded $\mathcal S_0$-definable relations on bounded boxes, and all subsets of all powers of the time integers. This structure defines neither time multiplication nor a nontrivial eventually $R$-invariant set, where invariance is tested externally.

\par\addvspace{5pt}\noindent\textbf{Proof.} Theorem~1 of \cite{RSW} applies because $M_m/m!$ is log-convex and $\sum M_m/M_{m+1}$ diverges, and $M_m\ge m!$ includes restricted analytic functions. Code time by integer and fractional parts in disjoint integer and $\mathcal S_0$ sorts. Addition uses a carry, bounded predicates use finitely many integer parts, and $P$ uses only the fractional part with bounded output. Every formula gives a finite union of rectangles by closure under Boolean operations and projection. A unary time set therefore has only finitely many possible fractional slices, each a finite union of points and intervals. This excludes the rationals, which multiplication and the named integers would define. It also gives a fixed positive length of a constant-membership interval in each unit cell. But $Rt-t\to0$ by $B'(x)=O(1/x)$ \cite[\ensuremath{\mathsection}2]{G3}, and every sufficiently late $[t,Rt]$ meets both the invariant set and its complement by the periodic extension in \ensuremath{\mathsection}1.2. \unskip\nobreak\hfill\ensuremath{\square}

This comparison language does not name $R$ or the numerical interpretation. The conclusion does not transfer automatically to $\mathcal M$.

\section{Residual estimates and uniform level bounds}

\subsection{Differences of translates}

The proof of \cite[Lemma~4.2]{G} gives $U^{(j)}(x)=O_j(x^{-j})$ for $U=A,B$ and $j\ge1$, and bounds fixed time derivatives of the unit increment by a polynomial in $x=X(s)$ times $e^{-x}$. For the counting arguments we need logarithmic derivatives and relative errors uniform over separated shifts. Write $x=X(s)$, $\rho=Q-P$ and
\[
\begin{gathered}
q_0(s)=Q(s+1)-Q(s)=F(x),\\
F(x)=A(x+\varepsilon_0(x))-A(x),\qquad
\varepsilon_0(x)=\log(1+\delta e^{-x}).
\end{gathered}
\]
The identity follows from $E_p(x+\varepsilon_0(x))=E_q(x)$. Telescoping gives $\rho(s)=-\sum_{j\ge0}q_0(s+j)$.

\par\addvspace{5pt}\noindent\textbf{Lemma~3.1 (coordinate derivatives and residuals).} For $C=A,B$ we have
\[
\frac{1}{x\log^2x}\ll C'(x)\ll\frac1x,\qquad
(\log C')^{(j)}(x)=O_j(x^{-j})\quad(j\ge1).
\]
For $x=X(s)$ the residual satisfies
\[
\begin{gathered}
\rho(s)\sim-\delta A'(x)e^{-x},\qquad
\frac{\rho(Rs)}{\rho(s)}\to e^{-a},\\
\rho'(s)=\delta A'(x)e^{-x}X'(s)\bigl(1+O(x^{-1})\bigr).
\end{gathered}
\]
Put $r_\tau(s)=\rho(s)-\rho(s+\tau)$ for $\tau\ge0$. Fix $\eta_0>0$. For $w=\rho$ and uniformly for $w=r_\tau$ with $\tau\ge\eta_0$, we have on a common tail
\[
w'=-q_0'(1+\mu_w),\qquad |\partial_s^j\mu_w|\le C_j e^{-b_j X(s)}\quad(b_j>0,\ j\ge0).
\]
Moreover, $w'\ne0$, $-w''/w'>0$ and the reciprocal of this last quantity tends to zero with every fixed derivative.

\par\addvspace{5pt}\noindent\textbf{Proof. Coordinate derivatives.} For $C=A,B$ with parameter $r=p,q$ respectively, put $l(x)=\log(x+r)$ and $\lambda_C=\log C'$. Then
\[
C'(x)=C'(l(x))/(x+r),\qquad \lambda_C(x)=\lambda_C(l(x))-l(x).
\]
On a tail $c_1/x^2\le C'(x)\le c_2/x$. Indeed $x^2/((x+r)l(x)^2)\ge1$ eventually, so the lower bound propagates from a compact starting interval by the first identity. For the upper bound first propagate boundedness, then apply the identity once. In particular $C'(x)\gg 1/(x\log^2 x)$ by substituting $C'(l(x))\ge c_1/l(x)^2$. For every $m\ge1$, $\lambda_C^{(m)}(x)=O_m(x^{-m})$. For $m=1$ use $\lambda_C'(x)=(\lambda_C'(l(x))-1)/(x+r)$. For $m\ge2$ each term involving a derivative of $\lambda_C$ of order below $m$ has a product of derivatives of $l$ of total order $m$. It is $O_m(x^{-m})$ by induction and $l^{(j)}=O_j(x^{-j})$. The term from $-l$ has the same bound. In the estimate for $x^m|\lambda_C^{(m)}(x)|$ the coefficient of $l(x)^m|\lambda_C^{(m)}(l(x))|$ is $(x/((x+r)l(x)))^m<1/2$ eventually. Iteration down to a compact interval proves the assertion.

Consequently $(C')^{(m)}=O_m(C'x^{-m})$ and $(1/C')^{(m)}=O_m(x^{-m}/C')$. If $h^{(m)}=O_m(x^{-1-m})$ for all $m\ge0$, then every fixed derivative of $h(X(s))$ tends to zero. Indeed apply $(1/B')\partial_x$ repeatedly. At order $j$ each product contains $j$ factors from $1/B'$ and one from $h$, with a total of $j$ differentiations, giving $O_j(x^{-1}\log^{2j}x)$.

Write $F=e^{-x}G$. From
\[
G=e^x\varepsilon_0(x)\int_0^1 A'(x+z\varepsilon_0(x))\,dz
\]
we have $G=\delta A'(x)(1+O(e^{-x}))$ and $G^{(m)}=O_m(A'(x)x^{-m})$. Indeed the derivatives of positive order of $e^x\varepsilon_0(x)$ and all derivatives of $\varepsilon_0$ are $O_m(e^{-x})$, and $A'$ at the perturbed argument is comparable to $A'(x)$ by the bound on $\lambda_C'$. Since $G'=O(A'/x)$ and $\delta\ne0$, we have $J_0=G-G'=\delta A'(x)(1+O(x^{-1}))$ with the same fixed-order derivative bounds. In particular $F'=-e^{-x}J_0$ is eventually nonzero and
\[
-F''/F'=1+e_0,\qquad e_0=-J_0'/J_0,\qquad e_0^{(m)}=O_m(x^{-1-m}).
\]
With $\beta=1/X'=B'(X)$ and $\Lambda_0=-q_0''/q_0'$ we obtain
\[
\beta\Lambda_0=1+e_0(X)+\beta'.
\]
Both $\beta$ and $e_0(X)$ tend to zero with all fixed derivatives. Hence $\Lambda_0>0$ eventually and $1/\Lambda_0$ tends to zero with all fixed derivatives.

\par\addvspace{5pt}\noindent\textbf{Uniform separation of residuals.} We prove in particular that, uniformly for $\tau\ge\eta_0$,
\[
r_\tau'\ne0,\qquad \Lambda_\tau=-r_\tau''/r_\tau'>0,\qquad
\partial_s^m(1/\Lambda_\tau)\longrightarrow0\quad(m\ge0).
\]
Indeed the preceding bounds applied to $q_0$ and $1/q_0'=-e^x B'(x)/J_0(x)$ bound their order-$m$ derivatives by $C_m x^{d_m}e^{-x}$ and $C_m x^{d_m}e^x$ respectively. Since $X'/X\ge c>0$, $y=X(s+\eta)\ge xe^{c\eta}$. Each derivative of $q_0'(s+\eta)/q_0'(s)$ is bounded by a polynomial in $x,y$ times $e^{x-y}$. For $\eta\ge\min(1,\eta_0)$ this is $O_m(e^{-c' y})$ for some $c'>0$. The sums over $\eta=j\ge1$ and $\eta=\tau+j$, $j\ge0$, are $O_m(e^{-c'' x})$ by geometric growth of $y$. The same estimates justify termwise differentiation of the original series. Thus $r_\tau'=-q_0'(1+\mu)$ with all derivatives of $\mu$ exponentially small, and $\Lambda_\tau=\Lambda_0-\mu'/(1+\mu)$ gives the claim. The same calculation without the second sum applies to $\rho$. Since $-q_0'(s)=e^{-x}J_0(x)X'(s)$, the relative error in $\rho'$ is $O(x^{-1})$ from $J_0$ plus $O(e^{-b_0x})$ from $\mu_\rho$. The undifferentiated tail starting at $j=1$ is $O(e^{-X(s+1)/2})$, negligible compared with $A'(x)e^{-x}$ since $X(s+1)=e^x-q$. Thus $\rho(s)\sim-q_0(s)\sim-\delta A'(x)e^{-x}$. Replacing $x$ by $x+a$ gives the ratio limit since $(\log A')'=O(1/x)$ implies $A'(x+a)/A'(x)\to1$. \unskip\nobreak\hfill\ensuremath{\square}

\par\addvspace{5pt}\noindent\textbf{Proof of Theorem~2.} Translate by the smaller shift and reverse the sign if necessary. Write $\Delta(s)=Q(s+\tau)-Q(s)$, $\tau>0$. The closed period group of $P$ is $d\mathbb Z$ for some $d>0$. Choose $\tau=kd+\varepsilon$, $k\ge0$ integral and $|\varepsilon|\le d/2$. Then
\[
\Delta=P(s+\varepsilon)-P(s)-r_\tau(s).
\]
We use the finite-cover argument of Theorem~1 also for compact families. If at each phase and parameter some positive derivative is nonzero, take a finite cover by products of phase intervals and parameter neighborhoods with that derivative bounded away from zero. This bounds level counts also under uniformly small perturbations in the finitely many derivatives used. For zero counts the derivative of order zero may also be used.

For $|\varepsilon|$ bounded away from zero, the phase difference is quasianalytic and nonconstant, since a constant difference must vanish by boundedness. All fixed derivatives of $\rho$ tend to zero by Theorem~1 and periodicity, so the same holds for $r_\tau$ uniformly over $\tau\ge0$. The compact-family argument applies. For $k=0$ and small $\tau>0$, the quotient $\Delta/\tau=\int_0^1Q'(s+z\tau)\,dz$ approaches the nonconstant $P'(s)$ in the same sense as $s\to\infty$, $\tau\to0$.

For $k\ge1$ we have $\tau\ge d/2$. Put $\Lambda_\tau=-r_\tau''/r_\tau'$ as in Lemma~3.1, with $\eta_0=d/2$. At $\varepsilon=0$ the residual is strictly monotone. Otherwise let $a_\varepsilon=(P(\cdot+\varepsilon)-P)/\varepsilon$. Then
\[
\Delta'=0\iff a_\varepsilon'/r_\tau'=1/\varepsilon,
\qquad (a_\varepsilon'/r_\tau')'=0
\iff a_\varepsilon'+\Lambda_\tau^{-1}a_\varepsilon''=0.
\]
The last expression on the right approaches $P''$ in every fixed derivative as $s\to\infty$, $\varepsilon\to0$, uniformly in $k\ge1$. Quasianalyticity and periodic nonconstancy imply $P''$ has no flat zero. The zero count is uniformly bounded for all sufficiently small $|\varepsilon|$ and late $s$. Two applications of Rolle's theorem bound the level count of $\Delta$. Choosing the small cutoff first and using its closed complement for the first case completes the proof. \unskip\nobreak\hfill\ensuremath{\square}

\subsection{Uniform bounds for arbitrary finite sums}

\par\addvspace{5pt}\noindent\textbf{Proof of Theorem~3.} Here the shifts can coalesce at several rates. We keep the derivative estimates of \ensuremath{\mathsection}3.1 but replace the case analysis by successive elimination. All real linear combinations in this proof are external.

\par\addvspace{5pt}\noindent\textbf{Step~1. Estimates for the residual.} Write $f=\rho'$, $\Lambda=-f'/f$, $\omega=\log X$. On a sufficiently late ray
\[
f\ne0,\qquad cX\le\Lambda\le CX\omega^2,\qquad
\Lambda'\ge c\Lambda,\qquad
|\Lambda^{(j)}|\le C_j\omega^{N_j}\Lambda. \tag{2}
\]
By Lemma~3.1 with $w=\rho$ we have $f=-q_0'(1+\mu)$ with all fixed derivatives of $\mu$ exponentially small in $X$. Thus $\Lambda=X'(1+e_0(X)+\beta')-\mu'/(1+\mu)$ in that notation. For $x=X(s)$ we have $cx\le X'\le Cx\log^2 x$. Applying $(1/B')\partial_x$ repeatedly to $1/B'$ gives $|(X')^{(j)}|\le C_j X'\omega^{2j}$ by the product bounds in \ensuremath{\mathsection}3.1. Moreover $(\log B')'(x)=((\log B')'(\log(x+q))-1)/(x+q)\sim-1/x$. Consequently $X''/X'=-(\log B')'(X)X'\ge X'/(2X)\ge c$ on a tail, whereas the factor $1+e_0(X)+\beta'$ tends to one with all positive derivatives tending to zero. Indeed, dividing $\Lambda$ by $X'$ gives a factor $b(s)\to1$ with $b'(s)\to0$, since $1/X'=\beta$ and the correction involving $\mu$ is exponentially small with all fixed derivatives. Thus $\Lambda'/\Lambda=X''/X'+b'/b$ is bounded below by a positive constant. The product rule gives the remaining derivative bounds in (2).

\par\addvspace{5pt}\noindent\textbf{Step~2. Eliminating close shifts.} Order the shifts increasingly. Start with $f_1(s,u)=f(s+u)$. At step $k$ let $\lambda_k=\partial_s\log|f_k|$ where defined, and put
\[
\mu_k(s)=1/\lambda_k(s,u_k),\qquad
\mathcal D_k y=y-\mu_k y',\qquad f_{k+1}(s,u)=\mathcal D_k f_k(s,u).
\]
We prove that $f_k$ is nonzero for $u>u_{k-1}$ (all $u\ge0$ at step one), and that the logarithmic derivative extends smoothly to the lower endpoint as
\[
\lambda_k(s,u)=-\Lambda(s+u)+V_k(s,u),\qquad
|\partial_s^i\partial_u^j V_k|\le C\omega(s+u)^N.
\]
Constants may depend on the orders and $k$, never on the previous shifts. For any finite set of derivative orders take the maximum of the required thresholds. Each induction step uses only finitely many additional derivatives for any given order. This holds initially with $V_1=0$. At the next step $\lambda_k<0$ and $\Theta_k=-\partial_u\lambda_k\ge c'\Lambda(s+u)>0$ on a common tail by (2). For $u\ge u_k$ set
\[
\overline{\Theta}_k(s,u)=\int_0^1 \Theta_k(s,u_k+z(u-u_k))\,dz.
\]
Then
\[
f_{k+1}(s,u)=f_k(s,u)\frac{(u-u_k)\overline{\Theta}_k(s,u)}{\lambda_k(s,u_k)}.
\]
This kills the selected shift, and leaves the later ones nonzero. The small gap disappears upon logarithmic differentiation in $s$:
\[
\lambda_{k+1}=\lambda_k+\partial_s\log \overline{\Theta}_k-\partial_s\log|\lambda_k(s,u_k)|.
\]
This formula supplies the extension, without taking the logarithm of a vanishing function at the endpoint. Each mixed derivative of $\Theta_k$ is bounded by $C\omega(s+u)^N \Theta_k$ by (2) and the induction bounds. Differentiation under the integral introduces factors $z^j\le1$, so the same relative bounds hold for $\overline{\Theta}_k$ by monotonicity of $\omega$ and positivity of the integrand. In detail, with $v=u_k+z(u-u_k)$, the integral of $z^j|\partial_s^i\partial_v^j \Theta_k(s,v)|$ is at most $C\omega(s+u)^N \overline{\Theta}_k(s,u)$. The derivatives of positive order of the logarithms are therefore polynomially bounded in $\omega(s+u)$, also for the last term since $u_k\le u$. This proves the induction. In particular
\[
|\mu_k^{(i)}(s)|\le C\omega(s+u_k)^N/\Lambda(s+u_k)\longrightarrow0
\]
uniformly in all the shifts. Only finitely many steps are required. For a positive solution $e_k'/e_k=1/\mu_k$, $\mathcal D_k y=-\mu_k e_k(y/e_k)'$. Each step therefore costs at most one zero when bounding the zeros of the input by those of the output.

\par\addvspace{5pt}\noindent\textbf{Step~3. Normalization of the phases.} Write $\Phi(s)=\sum c_iP'(s+u_i)$, and let $\|h\|_r$ be the maximum of the sup norms through derivative order $r$ on one period. We claim
\[
\|\Phi\|_r\le K_r\|\Phi\|_0. \tag{3}
\]
By homogeneity take $\sum c_i^2=1$ and reduce the phases to $[0,1]$. Only members with $\Phi\not\equiv0$ require normalization. Distinct shifts can coincide modulo one and cancel even under this coefficient constraint. On a bounded number of periods the family and every fixed derivative are definable in the polynomially bounded o-minimal field $\mathcal S_0$ of \cite[Theorem~1]{RSW} used in \ensuremath{\mathsection}2. In particular each unnormalized derivative has a uniform bound.

If (3) fails for some $r\ge1$, definable choice gives members $\Phi_t$ with $\|\Phi_t\|_r>t\|\Phi_t\|_0>0$ for all large real $t$. Polynomial boundedness applied to $1/\|\Phi_t\|_0$ gives $\|\Phi_t\|_0\ge t^{-D}$ eventually for some fixed $D$. With $D$ fixed, choose an integer $k>\max\{r,Dr\}$ and put $\alpha_t=\|\Phi_t\|_0$, which tends to zero, and $h=\alpha_t^{1/k}$. Taylor expansion at $s$ evaluated at $s+jh$, $0\le j<k$, has remainder $O_k(h^k)$ by the uniform $k$th derivative bound. Inverting the fixed Vandermonde matrix bounds $h^i|\Phi_t^{(i)}(s)|$ by $C_k \alpha_t$ for $i<k$. Hence $t<C_k \alpha_t^{-r/k}\le C_k t^{Dr/k}$, impossible for $k>Dr$. This proof requires no asymptotic power expansion.

By (3) the functions $\Phi/\|\Phi\|_0$ for nonzero $\Phi$ have compact closure in the smooth topology on the circle, by Arzelà--Ascoli and diagonal extraction. Every limit $v$ is definable on a bounded phase interval in $\mathcal S_0$. Choose real parameter tuples $\xi_n$ whose normalized functions converge smoothly to $v$. Form an ultrapower of $\mathcal S_0$ by a nonprincipal ultrafilter on the positive integers and let $\xi^*$ denote the class of $(\xi_n)$. This elementary extension is tame because each cut it induces on the Dedekind complete real line has a supremum in the extended reals. The Marker--Steinhorn theorem gives definability of the type of $\xi^*$ over $\mathcal S_0$ \cite[Theorem~2.1]{MS94}. We use the proof in \cite[Theorem~2.3, preprint version]{AG}, which addresses the gap discussed in \cite[\ensuremath{\mathsection}1.3]{AG}.

Write $\widehat\Phi$ for the normalized family on a bounded interval containing $[0,1]$ in its interior. The relation $\widehat\Phi(\theta,\xi^*)>y$ on real pairs $(\theta,y)$ is therefore definable in $\mathcal S_0$. Uniform convergence makes $v(\theta)$ the standard part of $\widehat\Phi(\theta,\xi^*)$. The fiber contains every $y<v(\theta)$ and no $y>v(\theta)$, so its supremum is precisely $v(\theta)$, including at the seam.

No such limit has a flat zero. At a flat zero $\theta$ a definable smooth function must vanish on a neighborhood. Otherwise on one side it is eventually nonzero by o-minimality and $1/|v(\theta\pm1/t)|$ grows faster than every power by Taylor's theorem. This contradicts polynomial boundedness. The flat locus is open and is closed by continuity of all derivatives. The circle is connected and $\|v\|_0=1$, so the flat locus is empty. Compactness of the closure times the circle now gives a fixed $r$ and $\epsilon>0$ with
\[
\max_{0\le j\le r}|\Phi^{(j)}(s)|\ge\epsilon\|\Phi\|_0
\]
at every point for every nonzero member.

\par\addvspace{5pt}\noindent\textbf{Step~4. Counting.} In $S'=\Phi+\sum_i c_i f_1(s,u_i)$ each operator eliminates one residual term and carries the remaining terms to the next stage. An empty operator product denotes the identity. If $\Phi=0$ identically, then $\mathcal D_{m-1}\cdots \mathcal D_1 S'=c_m f_m(s,u_m)$ has no zeros. Thus $S'$ has at most $m-1$ zeros on the entire late ray, so every level of $S$ has at most $m$ points there. Otherwise $\mathcal D_m\cdots \mathcal D_1 S'=\mathcal D_m\cdots \mathcal D_1\Phi$. Dividing by $\|\Phi\|_0$, the latter differs from the normalized phase by $o(1)$ in $C^{r+1}$ uniformly on late unit intervals. Indeed each term of the difference contains a derivative of some $\mu_k$ of order at least zero, and (3) controls the other factors through order $r+1+m$. The lower bound from Step~3 persists with $\epsilon/2$. A uniform upper bound through order $r+1$ gives a fixed mesh on which one derivative of order at most $r$ stays nonzero on each piece, by choosing it at the left endpoint. Rolle's theorem bounds the zero count uniformly. Undo the $m$ operators and apply Rolle once more to count any level of $S$. \unskip\nobreak\hfill\ensuremath{\square}

For example $c_1f(s)+c_2f(s+h)$ with $h>0$ and nonzero coefficients has at most one zero on the late ray. The ratio $f(s+h)/f(s)$ has strictly negative logarithmic derivative by (2). This also explains why direct division by a residual sum can be unsafe. For any late $s_0$, taking $c_1=f(s_0+h)$ and $c_2=-f(s_0)$ produces a zero at $s_0$.

\section{Applications to translation errors and definability}

\subsection{Oscillation and translation error}

For a continuous real observable $f$ on the required interval, set $t_j=R^jt$, $I_j=[t_j,t_{j+1}]$ and
\[
\operatorname{osc}_f(t)=\max_{I_0}f-\min_{I_0}f,\qquad
\Delta_{f,n}(t)=\max_{s\in[t,t_n]}|f(Rs)-f(s)|.
\]
Here $\operatorname{osc}_f$ denotes oscillation. There is no definability requirement in the next result.

\par\addvspace{5pt}\noindent\textbf{Proposition~5.} On a sufficiently late fixed ray $t\ge t_{\min}$, let $f(s)=h(W(s))$ where $h=P$ or $Q$, and $W$ is continuous strictly increasing with image in the range of inputs covered by Theorem~1. Suppose uniformly over the family and starts that $W(t_n)-W(t)=o(n)$ as $n\to\infty$. Then some fixed $N\ge2$ works throughout the family:
\[
\operatorname{osc}_f(t)\le2(N-1)\Delta_{f,N-1}(t). \tag{4}
\]
The same conclusion holds after any continuous strictly monotone transformation of the output.

\par\addvspace{5pt}\noindent\textbf{Proof.} Let $C$ bound the level count per unit interval in Theorem~1 for both choices of $h$. By uniform sublinear growth choose $N\ge2$ so large that $C(1+W(t_N)-W(t))<N$ for every admissible choice. If (4) fails for this $N$, transport both extrema of $I_0$ by $R^j$ for $0\le j<N$. Their values change by at most $j\Delta_{f,N-1}$, so each cell has values strictly on both sides of the same initial midlevel. The resulting $N$ interior level points have distinct images under $W$ at one level of $h$, even after a strictly monotone output change. Covering $[W(t),W(t_N)]$ by at most $1+W(t_N)-W(t)$ unit intervals contradicts the choice of $N$. \unskip\nobreak\hfill\ensuremath{\square}

\par\addvspace{5pt}\noindent\textbf{Applications.} From \cite[\ensuremath{\mathsection}\ensuremath{\mathsection}2--3]{G3}, $Y\sim X$, $Y'/X'\to1$, and $X'/X=1/(X B'(X))$ is bounded below by a positive constant since $B'(x)=O(1/x)$ \cite[\ensuremath{\mathsection}2]{G3}. Thus on a sufficiently late ray $Y>0$, $(\log Y)'\ge c_0>0$ and $a/2\le Y(Rs)-Y(s)\le2a$. The last bounds follow by integrating $X'/2\le Y'\le2X'$ from $s$ to $Rs$. For $W(s)=Y^{-1}(bY(s))+\tau$, $b>0$, using the inverse on this ray, we get
\[
W(t_n)-W(t)\le c_0^{-1}\log\frac{Y(t_n)}{Y(t)}
\le c_0^{-1}\log(1+2an/Y(t_{\min})).
\]
Taking $b=1$ includes translations. For $Q$ require all shifted inputs to stay on its prescribed tail. Thus there are a fixed $n\ge2$ and $c>0$ such that $\Delta_{f,n}\ge c\operatorname{osc}_f$ throughout the family, even if multiplication exists. Indeed take $n=\max(2,N-1)$ and use monotonicity in the block length. For positive oscillation the ratio cannot tend to zero for every fixed $n\ge2$ along a single sequence of choices.

\subsection{Affine changes inside the numerical coordinate}

\par\addvspace{5pt}\noindent\textbf{Corollary~6.} For some fixed integer $N\ge2$, inequality (4) holds uniformly for $f=\chi\circ h\circ W$, where $h$ is $P$, $Q$ or a difference in Theorem~2, $\chi$ is continuous strictly monotone and
\[
W(s)=Y^{-1}(bY(s)+d_0)+\tau_0,\qquad b\ne0.
\]
Take $t\ge t_{\min}$ as in \ensuremath{\mathsection}4.1. Require the inverse to use the fixed late positive branch and all inputs to $h$ to lie in the region of the level bounds on $[t,t_N]$, including the endpoint needed for the last comparison. Equal shifts give a constant and are harmless.

\par\addvspace{5pt}\noindent\textbf{Proof.} Choose $N\ge2$ with $C(1+c_0^{-1}\log(4N))<N-1$, where $C$ bounds the unit level counts in Theorems~1 and 2. Consider $n=N$ cells. For $b>0$ discard the first cell. With $z=bY(t)+d_0>0$, $d_j=Y(t_j)-Y(t)$, the remaining image has length at most
\[
c_0^{-1}\log\frac{z+bd_n}{z+bd_1}\le c_0^{-1}\log(d_n/d_1)\le c_0^{-1}\log(4n)
\]
since $a/2\le Y(Rs)-Y(s)\le2a$. For $b<0$ discard the last cell and use $z=bY(t_n)+d_0$ and the reversed increments $Y(t_n)-Y(t_{n-j})$ with $|b|$. Failure of (4) would still give $N-1$ distinct points of one level in the retained image, contradicting the choice of $N$. \unskip\nobreak\hfill\ensuremath{\square}

In particular the level-count arguments of Proposition~5 and Corollary~6 work for the sums of Theorem~3 with fixed $m$ on their prescribed late input ranges. This handles common-input translations. It does not cover all unnested terms such as $Q(2s+u)+Q(s+v)$.

\subsection{A criterion with time-valued observations}

\par\addvspace{5pt}\noindent\textbf{Proposition~7.} Fix $t_{\min}$ sufficiently large that $Y$ is increasing on $[t_{\min},\infty)$ and $a/2\le Y(Rs)-Y(s)\le2a$ there. Definability of time multiplication in $\mathcal M$ is equivalent to the following assertion. There exist a jointly continuous definable family $W:K^m\times[t_{\min},\infty)\to\mathbb R_{\mathrm{time}}$ and a fixed $\eta>0$ such that for arbitrarily large integers $n$ there are a single parameter $\xi$ and a single $t\ge t_{\min}$ for which
\[
\operatorname{diam}W_\xi(I_j)\ge\eta\qquad(0\le j<n).
\]
In particular a uniform positive lower bound on the absolute differences of consecutive endpoint values suffices.

\par\addvspace{5pt}\noindent\textbf{Proof.} Under multiplication take $m=1$ and $W_\xi(s)=\psi^{-1}(\xi)s$ using \ensuremath{\mathsection}1.2. For any given finite block the shortest cell has positive length, so a sufficiently large multiplier works.

Conversely choose a fixed positive integer $m_0$ with $m_0\eta>1$. Then $\mathcal F(\xi,s)=\psi(P(m_0W_\xi(s)))$ is jointly continuous and definable by repeated addition. Each selected cell maps under $m_0W_\xi$ onto an interval containing a full period, so $\mathcal F$ takes values on both sides of a single fixed numerical level $\beta_0$ strictly between the extrema of $\psi\circ P$.

If multiplication fails, the induced expansion of $K$ does not define the natural numbers by integer transfer. For $u\ge Y(t_{\min})$, $\Delta_Y\ge0$, $0\le z\le1$ consider the closed definable set
\[
\mathcal F(\xi,Y^{-1}(u+\Delta_Y z))\le \beta_0.
\]
Call this set $E$. Closedness gives the $D_\Sigma$ hypothesis of \cite[Proposition~2.14, (1)$\Rightarrow$(3)]{HM}. Applied to the last coordinate with box $[0,1]$, it supplies one finite partition into closed intervals of positive length, using the interval convention in \cite[preprint p.~7]{HM}. For every parameter tuple $w=(\xi,u,\Delta_Y)$ some partition interval misses $E_w\setminus\operatorname{int}(E_w)$. The fiber is closed, so membership is constant on that connected interval. Its length is at least the minimum partition length $\ell>0$. With $u=Y(t)$ and $\Delta_Y=Y(t_n)-Y(t)$, the normalized cells have lengths at most $4/n$ by the increment bounds. Once $8/n<\ell$, even the two partial cells at the ends cannot cover the interval. It contains a whole cell, contradicting the crossing of $\beta_0$. \unskip\nobreak\hfill\ensuremath{\square}

Endpoint increments near one need not control the uniform error of a periodic observation inside the cells. The proof only uses crossing of a common level. Time-valued output matters here. The numerical map $Y$ itself has increments bounded below.

\subsection{A single return from the numerical field}

\par\addvspace{5pt}\noindent\textbf{Proposition~8.} Let $t_{\min}$ be as in Proposition~7. Let $L(\xi,z)$ be a fixed family definable in an exponentially bounded o-minimal expansion of the real exponential field. Then $W_\xi(s)=\psi^{-1}(L(\xi,Y(s)))$, $s\ge t_{\min}$, fails the width condition of Proposition~7. No continuity of $L$ is required. Here exponential boundedness means that every definable unary function is eventually bounded in absolute value by some fixed iterate of the exponential.

\par\addvspace{5pt}\noindent\textbf{Proof.} The images of the cells under $Y$ have lengths between $a/2$ and $2a$. Suppose arbitrarily long blocks work with width $\eta>0$. Uniform o-minimal monotonicity gives a bounded number of cuts into pieces of fixed sign and monotonicity, also cutting at a fixed large absolute threshold $M_*$. Discard cells touching cuts, at most two per cut. There remain arbitrarily long consecutive runs in a single piece. A piece with $|L|\le M_*$ cannot contain such a run since the monotone time output has bounded total variation there. Changing sign by oddness of $\psi$ and reflecting the input if needed, we obtain a member $l$ of a fixed definable family, increasing with $l\ge M_*$ on a long run.

Since $Y\sim X$ and $X(s+2)=E_q^{\circ2}(X(s))$, we have $\psi(v+2)\ge\exp(\psi(v))$ for large $v$. Fix $v_0$ from which this inequality holds and use $M_*\ge\max(1,\psi(v_0))$ in the cuts above. With $h_*=\lceil2/\eta\rceil$ and $C=2a(h_*+2)$, every interval of length $C$ inside the run contains at least $h_*$ full cells. On a full cell the increase of $\psi^{-1}\circ l$ equals its diameter, at least $\eta$. The total increase is at least $h_*\eta\ge2$. Thus $l(z+C)\ge\exp(l(z))$ wherever both arguments lie in the run. For every large real $r$ the existence of such an increasing $l\ge M_*$ and a starting point $z_0$ satisfying this inequality throughout $[z_0,z_0+r-C]$, with monotonicity on $[z_0,z_0+r]$, is a definable condition using only the numerical structure. Neither the cell partition nor $\psi$ occurs in this condition. Definable choice gives a member $l=l_r$ and $z_0=z_0(r)$ definably in $r$. Then $l(z_0+r)\ge\exp^{\circ\lfloor r/C\rfloor}(1)$, exceeding every fixed iterate of $\exp$ at $r$ eventually. Indeed for each fixed $k$, the remaining $\lfloor r/C\rfloor-k$ iterates already exceed $r$ by geometric growth. This contradicts exponential boundedness. \unskip\nobreak\hfill\ensuremath{\square}

\par\addvspace{5pt}\noindent\textbf{Remark (bounded coefficients).} For bounded coefficients and fixed $m$, sums $\sum c_iH(s+u_i)$ with $u_i\ge0$ also fail the width test, directly because $H'$ is bounded on a tail by Theorem~1 and $|I_j|\le a/(cX(t_j))\to0$ uniformly in $t\ge t_{\min}$ as $j\to\infty$. A large derivative at an isolated point is insufficient.

\section{Scope and limitations}

The level bound applies to common-input translates with cancellation of the linear term. For each fixed $m$ the family $\sum_i c_i H(s+u_i)$ with $u_i\ge0$ and $\sum_i c_i=0$ reduces to Theorem~3 after subtracting the constant $\sum_i c_i u_i$ and combining equal shifts. When all the combined coefficients vanish the function is constant. For general coefficients the linear part in $s$ need not cancel. Nor does a common shift argument treat different input rates or a nested composition. The width criterion in Proposition~7 leaves open the existence of a definable family outside the classes excluded here.

\section*{AI assistance}
OpenAI ChatGPT (GPT-6.3 Astra) developed and revised the arguments in the broader manuscript and prepared the first standalone draft. Its contributions included the real derivative estimates, the common-level argument and revisions to the inverse-branch, normalization and counting proofs.

Claude Opus 5.6 and Gemini 3.1 Pro provided AI reviews of earlier versions of the broader manuscript and of the first three standalone drafts. Both models also checked the formatting of the fourth and fifth standalone drafts. Claude proposed the weight, inverse branches, phase comparison, two-shift argument, finite-sum elimination and phase normalization. Gemini proposed tests using translation errors, rescalings and endpoint increments and discussed second differences and numerical growth.

OpenAI Codex (GPT-6) evaluated the reviews, rechecked proofs and original sources, and revised the manuscript. This work included checking the relative error for the residual derivative, deriving the affine comparison with the base-change limit and updating the references. Codex also prepared the LaTeX source and checked the typeset document.
\end{document}